\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,esint}
\usepackage[letterpaper,textwidth=15.65cm,textheight=23.2cm,
            centering,headsep=17pt]{geometry}
\usepackage{microtype,xcolor,array,booktabs,xurl}
\definecolor{ink}{HTML}{194B65}
\usepackage[unicode,colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\hypersetup{
  pdftitle={Explicit factors for multilinear Kakeya with a first-power determinant weight},
  pdfauthor={Yibo Peng, Haotian Tang, Zhihao Zheng},
  pdfsubject={Mathematics},
  pdfkeywords={Multilinear Kakeya, determinant weight, radial isotropy, Haar entropy, algebraic fibers}}
\ifdefined\pdfgentounicode\pdfgentounicode=1\fi
\ifdefined\pdfinterwordspaceon\pdfinterwordspaceon\fi

\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\numberwithin{equation}{section}

\title[Explicit first-power Kakeya factors]{Explicit factors for multilinear Kakeya with a first-power determinant weight}
\author[Y. Peng]{Yibo Peng\textsuperscript{1}}
\author[H. Tang]{Haotian Tang\textsuperscript{1}}
\author[Z. Zheng]{Zhihao Zheng\textsuperscript{2}}
\makeatletter
\renewcommand{\@setauthors}{%
  \begingroup
    \centering\author@andify\authors
    \vskip 12pt
    {\normalsize\scshape\authors\par}
    \vskip 5pt
    {\footnotesize
      \textsuperscript{1}\,School of Mathematical Sciences, Beijing Normal University, Beijing, China\par
      \textsuperscript{2}\,School of Physics and Astronomy, Beijing Normal University, Beijing, China\par}
    \vskip 6pt
  \endgroup}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{.78\linespacing\@plus.25\linespacing\@minus.12\linespacing}%
  {.28\linespacing}{\normalfont\normalsize\bfseries\raggedright}}
\makeatother

\date{}
\subjclass[2020]{Primary 42B25; Secondary 52C07, 26D15, 28A75}
\keywords{Multilinear Kakeya, determinant weight, Haar entropy, radial isotropy, algebraic fibers}

\begin{document}
\begin{abstract}
For every probability density on \(\mathbb R^n\) we explicitly construct one jointly measurable directional factor with integral at most one along every line and a simultaneous first-power determinant product bound with a common exceptional null set. This yields an \(O(n)\) weighted multilinear Kakeya endpoint constant for arbitrary sigma-finite direction measures and first-inverse Brascamp--Lieb factors on affine and regular algebraic fibers.
\end{abstract}
\maketitle
\section{Introduction and results}
For \(n\ge2\) write \(\pi_{v^\perp}\) for orthogonal projection onto the complement of \(v\in\mathbb S^{n-1}\). Let \(\sigma_1,\ldots,\sigma_n\) be any sigma-finite Borel measures on \(\mathbb S^{n-1}\), and \(f_j(v,\xi)\ge0\) jointly measurable on the corresponding bundle \(\xi\in v^\perp\). Define
\[
 A(x)=\int_{(\mathbb S^{n-1})^n}
       |\det(v_1,\ldots,v_n)|\prod_{j=1}^n
       f_j(v_j,\pi_{v_j^\perp}x)\prod_jd\sigma_j(v_j).
\]
The first-power weighted endpoint multilinear Kakeya inequality is known through polynomial methods, including Guth's endpoint theorem \cite{guth}, Carbery--Valdimarsson's Borsuk--Ulam proof \cite{cv}, and Zorin-Kranich's Kakeya--Brascamp--Lieb theorem \cite{zk}. Brazitikos and Carbery \cite[Introduction and Section 2.2.2]{bc} distinguished this first determinant weight from the square produced by their optimal-transport factors. We give a construction of factors for the first power without a polynomial bisecting theorem or Borsuk--Ulam. The explicit dimension upper bound is not claimed to be optimal.

He and Jian \cite[Theorem 1.1 and Corollary 1.2]{hj} announced transport-based endpoint Kakeya--Brascamp--Lieb inequalities for uniformly nondegenerate \(C^{1,1}\) submersions with controlled derivatives and uniform differential Brascamp--Lieb constant \(\Lambda\), with dependence \(\Lambda^2\). Their straight-tube corollary assumes a uniform positive wedge transversality \(\nu\) and gives \(\nu^{-2/(n-1)}\), attributing the sharp first-power dependence to Guth. This uniform-transversality transport theorem is prior, but neither result provides the unrestricted first-power wedge inside the direction integral or constructs a common factor with a bound on every line. Brazitikos--Carbery squared-weight transport factorization and these uniform-transversality estimates are prior transport approaches; the contribution here is the specific first-power pointwise construction.

\subsection{The factorization contribution}
The distinction is between the classical integrated endpoint and the explicit construction of a single \(g(x,v)\) from a probability density. The latter obeys the line bound for every line, not merely after averaging over directions, and a single exceptional null set in \(x\) works for every tuple of directions. The proof supplies the factor by a finite radial-isotropy iteration (with a computed stopping bound in exact-integral steps for every finite cube mixture), a one-dimensional variation estimate, and a tensor-product Haar entropy bound. Countable assembly yields the arbitrary density statement. Integrating the factor recovers the classical weighted endpoint for arbitrary sigma-finite direction measures. Theorem~\ref{higher} extends the pointwise construction to the first inverse Brascamp--Lieb constant and regular algebraic parts, with the fiber bound charged to polynomial degrees; general uniformly regular smooth curved fibers in \cite{hj} remain outside this scope.

\begin{theorem}\label{factor}
For every \(F\in L^1(\mathbb R^n)\) with \(F\ge0\) and \(\int F=1\), there is a jointly measurable finite-valued \(g:\mathbb R^n\times\mathbb S^{n-1}\to[0,\infty)\) such that
\begin{align}
 \int_{\mathbb R}g(y+tv,v)\,dt&\le1
    &&\text{for every line},\label{line}\\
 F(x)|\det(v_1,\ldots,v_n)|&\le (Cn)^n\prod_{i=1}^n g(x,v_i)
    &&\text{for a.e. }x\text{ simultaneously for all tuples}.\label{point}
\end{align}
Here \(C\) is an absolute constant. The construction uses integrations on cubes and real positive-definite matrix operations.
\end{theorem}
For the direction measures above, joint measurability gives measurable pullbacks by the continuous projection map on each fiber bundle. Nonnegative integrals with the sigma-finite product measures are understood by Tonelli, with zero factors contributing zero.
\begin{corollary}\label{kak}
There is an absolute constant \(C\) such that
\[
 \int_{\mathbb R^n}A(x)^{1/(n-1)}\,dx
 \le Cn\prod_{j=1}^n
 \left(\int_{\mathbb S^{n-1}}\int_{v^\perp}
          f_j(v,\xi)\,d\xi\,d\sigma_j(v)\right)^{1/(n-1)} .
\]
\end{corollary}
We also construct factors for general \(k\)-planes and regular algebraic fibers, with the first inverse Brascamp--Lieb constant (Theorem \ref{higher}). The starting observation is that normalization of a polynomial evaluation vector bounds its length on every line, even after a radial-isotropy matrix iteration. A local entropy estimate turns bounded second moment into a product of directional variations without losing additional powers of the determinant.

\section{A finite radial-isotropy iteration}
Let \(\nu\) be a probability formed by a finite convex combination of uniform probabilities on axis-parallel cubes of side length \(s>0\) contained in \([-R,R]^n\). For integer \(d\ge1\), let \(b(x)\) be the vector of monomials of total degree at most \(d\), including 1, of dimension \(D=\binom{n+d}{n}\). Starting with \(A_0=I_D\), for any invertible real matrix \(A\) define
\[
 \Phi(x)=\frac{A b(x)}{|A b(x)|},\qquad
 M=\int\Phi\Phi^\top\,d\nu,\qquad
 B=\tfrac12(I_D+DM),\qquad A_{\rm new}=B^{-1/2}A .
\]
This makes sense everywhere because the constant monomial keeps \(b\ne0\); moreover \(M\succeq0\) implies \(B\succeq I_D/2\succ0\), so the positive inverse square root exists and invertibility of \(A_{\rm new}\) is preserved. Radial isotropic position and numerical algorithms for it have a substantial prior literature, including the implicit Newton method of Jambulapati, Li and Tian \cite{jlt}. We use only an approximate upper bound and a direct descending-potential calculation for this continuous polynomial setting.

\begin{lemma}\label{iso}
After finitely many updates the matrix satisfies \(M\preceq2I_D/D\). With \(L=1+R+s\), the number of updates before this condition is
\[
 O\!\left(D(\log D+nd\log(CL/s)+d\log L)\right)
\]
for an absolute \(C\), counting exact integrals and real matrix operations.
\end{lemma}
\begin{proof}
Set
\[
 \mathcal L(A)=\int\log|Ab(x)|^2\,d\nu(x)
              -\frac{2}{D}\log|\det A|.
\]
On an update, the change in the first term is
\(\int\log(\Phi^\top B^{-1}\Phi)\,d\nu\le\log\operatorname{tr}(B^{-1}M)\)
by Jensen. If the eigenvalues of \(DM\) are \(t_i\ge0\), their mean is one since \(\operatorname{tr}M=1\). Thus
\[
 \operatorname{tr}(B^{-1}M)=D^{-1}\sum_i\frac{2t_i}{1+t_i}\le1
\]
by concavity of \(2t/(1+t)\). The determinant term changes by \(D^{-1}\log\det B\). The eigenvalues \(\lambda_i=(1+t_i)/2\) of \(B\) also have mean one. Therefore
\[
 \log\det B=-\sum_i(\lambda_i-1-\log\lambda_i).
\]
Whenever the target bound fails, some \(t_i>2\), hence \(\lambda_i>3/2\), and the last sum is at most \(-(\tfrac12-\log(3/2))\). Each unsuccessful update lowers the potential by a fixed positive constant divided by \(D\).

We bound the potential below. For an interval \(I\subset[-R,R]\) of length \(s\), a one-variable polynomial \(P\) of degree \(e\le d\) with a nonzero coefficient \(c_j\) satisfies
\begin{equation}\label{polylog}
 \fint_I\log|P|\ge\log|c_j|-d\log(CL/s).
\end{equation}
If \(e=0\), the estimate follows since \(CL/s\ge1\). Otherwise factor \(P(t)=a_e\prod_{l=1}^e(t-z_l)\). Expansion yields \(\sum_{j=0}^e|c_j|\le|a_e|\prod_l(1+|z_l|)\). For any complex root, projection onto the real axis can only decrease the logarithm, and centering the interval at the projected root minimizes its mean. The centered integral gives \(\fint_I\log|t-z_l|\,dt\ge\log s-C_0\), with \(C_0=1+\log2\). If \(|z_l|\le2(1+R)\), then \(1+|z_l|\le3L\), and this lower bound is at least \(\log(1+|z_l|)-\log(3e^{C_0}L/s)\). For \(|z_l|>2(1+R)\), one has \(|t-z_l|\ge |z_l|/2\ge(1+|z_l|)/3\) on \(I\), hence the mean is at least \(\log(1+|z_l|)-\log3\). Taking \(C\ge3e^{C_0}\) and summing the \(e\le d\) root estimates proves \eqref{polylog}.

For a multivariate polynomial with Euclidean coefficient norm one, some coefficient is at least \(D^{-1/2}\) in modulus. Regard it as a polynomial in the first variable retaining the coefficient polynomial containing this selected coefficient; apply \eqref{polylog} in the first variable almost everywhere in the remaining variables, since a nonzero coefficient polynomial vanishes only on a null set. Repeat in every variable, retaining the chosen coefficient at each step. The averaged logarithm on any original cube is at least \(-\frac12\log D-nd\log(CL/s)\). Integration is justified by truncating the negative parts and Tonelli, since the positive logarithms of the polynomials on bounded cubes are bounded. The same bound holds for the convex combination \(\nu\).

By scale invariance of \(\mathcal L\) assume \(|\det A|=1\). Its greatest singular value is at least one; if \(v\) is a corresponding unit right singular vector, \(|Ab(x)|\ge|\langle v,b(x)\rangle|\). The latter polynomial has coefficient norm one, so the lower bound just proved gives \(\mathcal L(A)\ge-\log D-2nd\log(CL/s)\). At the initial identity, \(|b(x)|^2\le D L^{2d}\), giving \(\mathcal L(I)\le\log D+2d\log L\). The specified step bound now follows by dividing the difference of these bounds by the uniform failed-step decrease. No floating-point bit complexity is asserted.
\end{proof}

\section{A bound on every line}
\begin{lemma}\label{variation}
For every invertible \(A\) and every line parameterized by arc length, its normalized polynomial evaluation \(\Phi=Ab/|Ab|\) satisfies
\[
 \int_{\mathbb R}|\partial_v\Phi(x+tv)|\,dt\le\pi d
       \qquad(v\in\mathbb S^{n-1}).
\]
\end{lemma}
\begin{proof}
Fix any finite increasing sequence \(t_i\), and take a standard Gaussian vector \(Z\in\mathbb R^D\). For two unit vectors \(u,w\) the probability that their inner products with \(Z\) have different signs is \(\angle(u,w)/\pi\), by rotation invariance in their span (the parallel cases follow directly). The signs of \(\langle Z,\Phi(x+t_i v)\rangle\) are those of the real polynomial \(p_Z(t)=\langle Z,Ab(x+tv)\rangle\) of degree \(\le d\). Almost surely it is not identically zero, because already at one fixed point its evaluation is a nondegenerate Gaussian; likewise every finite sample evaluation is nonzero almost surely. By the intermediate value theorem, each adjacent sign change yields a root in the open interval \((t_i,t_{i+1})\); these intervals are disjoint, with no endpoint evaluations zero, so there are at most \(d\) such distinct roots regardless of multiplicities. Taking expectations gives \(\sum_i\angle(\Phi(x+t_i v),\Phi(x+t_{i+1}v))\le\pi d\). Chord length is bounded by angle. The supremum of sums of the chord lengths on compact line intervals equals the integral of the speed of this smooth map, giving the result by exhaustion.
\end{proof}

\section{An entropy estimate for directional variations}
\begin{lemma}\label{entropy}
Let \(\psi:[0,1]^n\to\mathbb R^D\) be smooth with \(|\psi|\equiv1\). If \(\|\int\psi\psi^\top\|_{\rm op}\le1/B\) for \(B>0\), then
\[
 B\le C^n\prod_{i=1}^n\left(1+\int_{[0,1]^n}|\partial_i\psi|\right)
\]
for an absolute \(C\).
\end{lemma}
\begin{proof}
Take the tensor product of the standard orthonormal Haar bases on \([0,1]\) including the constant. Write \(a_\alpha\in\mathbb R^D\) for the vector coefficients of \(\psi\) and \(p_\alpha=|a_\alpha|^2\). Parseval gives
\[
 \sum_\alpha a_\alpha a_\alpha^\top=\int\psi\psi^\top,\quad
 \sum_\alpha p_\alpha=1,\quad p_\alpha\le1/B.
\]
The last follows by testing the matrix on \(a_\alpha/|a_\alpha|\) when nonzero. The entropy \(H(p)=\sum_\alpha p_\alpha\log(1/p_\alpha)\in[0,\infty]\), with zero terms defined as zero, is at least \(\log B\) by summing the pointwise inequality for positive masses. Coalesce the tail of each coordinate index into one state, leaving a finite prefix on each axis. On the resulting finite product space nonnegative relative entropy gives \(H(p^{(F)})\le\sum_i H(p_i^{(F)})\). Exhaust all coordinates by nested finite prefixes; these finite partitions refine monotonically, and their entropies increase to the full discrete entropies (every individual finite set of atoms is eventually separated). Thus \(H(p)\le\sum_iH(p_i)\); the finite bound on each marginal established below ensures this quantity is finite.

For coordinate \(i\), let \(L_i=\int|\partial_i\psi|\), and project just that coordinate onto the step functions on dyadic intervals of length \(2^{-k}\). The marginal mass outside this Haar subspace equals the squared \(L^2\) projection error. As \(|\psi|\le1\) pointwise and each interval average has norm at most one, the squared deviation is at most twice the absolute deviation. On an interval \(I\) of length \(h=2^{-k}\) with other coordinates fixed, the integral of the absolute deviation from the mean is at most \(h^{-1}\int_I\int_I|\psi(u)-\psi(v)|\,du\,dv\le h\int_I|\partial_i\psi|\) by the fundamental theorem of calculus along coordinate $i$. Thus after integrating other coordinates the marginal tail mass is at most \(2\cdot2^{-k}L_i\).

Choose the least \(k\ge0\) with \(2^k\ge1+L_i\). Group marginal indices into the first \(2^k\) basis elements, and the succeeding Haar levels \(k+j,\ j\ge0\), each with \(2^{k+j}\) functions. If the group index is \(J\) (first group index zero), then \(\Pr(J\ge j+1)\le2^{1-j}\) by the tail bound at scale \(k+j\). Consequently \(\mathbb E J=O(1)\). Its entropy is \(O(1)\) as well: compare finite coarsenings with the geometric probability \(2^{-(j+1)}\) by relative entropy and then refine. The coalesced tail cross-entropy is no greater than the original cross-entropy, giving \(H(J)\le(\mathbb E J+1)\log2<\infty\). Within each group the conditional entropy is at most the logarithm of the group's cardinality, whose expected value is \(k\log2+O(1)\). Thus the coordinate marginal entropy is at most \(k\log2+O(1)\le\log(C(1+L_i))\). Summing over \(i\) and exponentiating proves the inequality.
\end{proof}
An independent consequence is that if \(\phi_j\), \(1\le j\le D\), are real smooth orthonormal functions on the unit cube with \(\sum_j\phi_j^2=D\) everywhere, take \(\psi=D^{-1/2}(\phi_j)_j\). Its covariance is \(I_D/D\), and the lemma gives
\[
 \prod_i\left(1+D^{-1/2}\int\sqrt{\sum_j|\partial_i\phi_j|^2}\right)
 \ge C^{-n}D .
\]
For the tensor product of real trigonometric orthonormal bases with frequencies through \(N\), each one-variable basis has \(2N+1\) elements, constant pointwise squared sum \(2N+1\), and squared derivative sum \(\asymp N^3\). Thus \(D=(2N+1)^n\) and each bracket is comparable to \(1+N\); this checks sharpness in the power of \(D\) in this consequence.

\section{Local determinant control}
\begin{lemma}[Local determinant control]\label{lem:local}
Suppose the map \(\Phi\) of Lemma \ref{iso} satisfies \(M\preceq2I_D/D\) and \(\nu\) has density at least \(m>0\) on an axis-aligned cube \(Q\) of side \(s_0\). For every tuple of unit vectors we have
\begin{equation}\label{local}
 mD|\det(v_1,\ldots,v_n)|\le
 C^n\prod_{i=1}^n\left(n^2/s_0+\fint_Q|\partial_{v_i}\Phi|\right).
\end{equation}
\end{lemma}
\begin{proof}
If the tuple is dependent, the left side is zero. Otherwise tile \(\mathbb R^n\) by parallelepipeds with edge vectors \(\ell v_i\), \(\ell=s_0/(4n^2)\), based on the corresponding lattice. Each tile has volume \(\ell^n|\det(v_1,\ldots,v_n)|\) and diameter at most \(n\ell\); every point of \(Q\) at distance at least \(n\ell\) from its boundary lies in a full tile inside \(Q\). Their union therefore has relative volume at least \((1-1/(2n))^n\ge1/2\), the last inequality by Bernoulli. For each full tile \(P\), pull back \(\Phi\) along the affine linear map from \([0,1]^n\) onto \(P\). Its second moment has operator norm at most \(2/(mD|P|)\), by the density lower bound and positivity of the integrand in the matrix moment. Its \(i\)-th direction variation integral is \(\ell\fint_P|\partial_{v_i}\Phi|\). Lemma \ref{entropy} gives
\[
 mD\ell^n|\det(v_1,\ldots,v_n)|/2
 \le C^n\prod_i(1+\ell\fint_P|\partial_{v_i}\Phi|).
\]
Take logarithms, average over full tiles (their volumes are equal), and apply concavity of the logarithm separately to each factor. The averages over the union are at most twice the averages over \(Q\), since the integrands are nonnegative. Divide out \(\ell^n\) and enlarge the absolute constant to obtain \eqref{local}. No reciprocal power of the determinant appears; even arbitrarily ill-conditioned bases have the same tile diameter bound.
\end{proof}

\section{Constructing the directional factor}
First let \(F\) be a finite nonnegative grid step density with mass one, with grid side \(s\) and support contained in a ball of radius \(R\ge s\). Use half-open cubes to assign boundary values. Redistribute the mass of each full cell uniformly on its concentric cube with three times the side length, summing these probabilities with the cell masses. The resulting probability \(\nu\) satisfies: for \(F(x)>0\) its density on \(Q_x=x+[-s/2,s/2]^n\) is at least \(3^{-n}F(x)\), since \(Q_x\) lies within the corresponding tripled cell. Apply Lemma \ref{iso} to this mixture (with side \(3s\), enlarging the containing box by a fixed factor) for any integer \(d\ge 2n^2 R/s\), and take the resulting \(\Phi\). Put
\[
 g_F(x,v)=\frac{{\bf1}_{\{F>0\}}(x)}{(\pi+1)d}
          \left(\frac{n^2}{s}+\fint_{Q_x}|\partial_v\Phi(z)|\,dz\right).
\]
The constant term has integral at most \(2Rn^2/s\le d\) on every line; by Fubini and Lemma \ref{variation}, the cube-average term has integral at most \(\pi d\) on every line (average the full line integrals with each fixed translating vector). This proves \eqref{line}. Apply \eqref{local} on \(Q_x\) with \(m=3^{-n}F(x)\) and \(D=\binom{n+d}{n}\). We get
\[
 F(x)|\det(v_i)|\le C^n\frac{d^n}{\binom{n+d}{n}}
                     \prod_i g_F(x,v_i)
      \le C^n n!\prod_i g_F(x,v_i),
\]
because \(\binom{n+d}{n}=\prod_{j=1}^n(d+j)/j\ge d^n/n!\) and \(n!\le n^n\). Thus the constant is independent of the chosen degree and grid. It proves \eqref{point} in this step case with the same exceptional set for every tuple, namely there is no required exception away from the chosen cell boundaries. For \(F=0\) the inequality is trivial. Extending \(g_F(x,\cdot)\) to all of \(\mathbb R^n\) by positive homogeneity of degree one, it is a seminorm (nonnegative combinations of \(|v|\) and \(|D\Phi(z)v|\)) at each \(x\).

For an arbitrary density \(F\) set \(r_0=F\), \(m_i=\int r_i\). If \(m_i=0\) stop. Otherwise for integers \(l\ge0\), cut \(r_i\) to \([-2^l,2^l)^n\) and take its grid averages on cubes of side \(2^{-l}\), zero outside. Choose the first \(l\) for which the resulting nonnegative step function \(P_i\) satisfies
\(\|P_i-r_i\|_1\le 2^{-n}m_i\);
such \(l\) exists by \(L^1\) convergence of the expanding-box conditional averages. Put \(a_i=\int P_i\) and \(r_{i+1}=(r_i-P_i)_+\). The choice ensures \(0<a_i\le m_i\), \(m_{i+1}\le2^{-n}m_i\), hence \(a_i\le2^{-ni}\). Iterating \(r_i\le P_i+r_{i+1}\) and using \(r_i\downarrow0\) almost everywhere (by monotonicity and the mass bound) gives \(F\le\sum_iP_i\) a.e. For each chosen integer \(l_i\), the normalized \(F_i=P_i/a_i\) has grid side \(s_i=2^{-l_i}\) and support radius \(R_i=\sqrt n\,2^{l_i}\ge s_i\). One can use its own degree \(d_i=\lceil2n^2R_i/s_i\rceil\) in the construction. The cancellation of \(d_i^n\) against the monomial dimension bound above gives the same absolute factor constant, independent of \(d_i,R_i,s_i\). Form the finite-step factor \(g_{F_i}\), and define
\[
 g(x,v)=\tfrac12\sum_i a_i^{1/n}g_{F_i}(x,v).
\]
The line integral is at most \(\tfrac12\sum_i2^{-i}\le1\). The product of \(n\) sums dominates the same-index products, so
\[
 F(x)|\det(v_i)|\le \sum_h a_h F_h(x)|\det(v_i)|
      \le (2Cn)^n\prod_i g(x,v_i)
\]
on the common full-measure set where the density is covered. By each coordinate line bound and Fubini, the seminorm series is finite at the \(n\) standard coordinate vectors for almost every \(x\). On this common full-measure set subadditivity and homogeneity give \(g(x,v)\le\sum_{j=1}^n|v_j|g(x,e_j)\le\sum_jg(x,e_j)<\infty\) for all unit vectors. Set the factor equal to zero on the exceptional \(x\)-set, which is measurable and does not increase the integral on any individual line. Joint measurability follows from the finite factors (continuous in \(v\) at fixed \(x\), measurable in \(x\)) and the countable sum with the same exceptional set for all \(v\). This proves Theorem \ref{factor}.

\section{Endpoint integration and a necessity test}
It suffices to treat positive finite masses \(M_j=\int f_j\) in Corollary \ref{kak}; if one mass is zero, by Fubini its evaluations \(f_j(v,\pi_{v^\perp}x)\) vanish for almost all \(x\) and almost all directions, and the conclusion is trivial with zero factors, while infinite right side with other masses positive imposes no constraint. Put \(U=A^{1/(n-1)}\), \(U_N={\bf1}_{|x|\le N}\min(U,N)\) and \(I_N=\int U_N\). When \(I_N>0\), apply Theorem \ref{factor} to \(F=U_N/I_N\) and form
\[
 B_j(x)=\int g(x,v) f_j(v,\pi_{v^\perp} x)\,d\sigma_j(v).
\]
By Tonelli with the orthogonal decomposition \(x=\xi+tv\) and the every-line bound \eqref{line}, \(\int B_j\le M_j\). The shared exceptional set in \eqref{point} permits integrating over the direction tuples and gives
\[
 U_N^n/I_N\le F A\le (Cn)^n\prod_j B_j .
\]
Indeed \(U_N^{n-1}\le U^{n-1}=A\), giving the first inequality where \(U_N>0\). Where \(U_N=0\) use just the zero left side and nonnegative right side without forming \(0\cdot\infty\). Taking \(n\)-th roots, integrating and applying H\"older gives \(I_N^{(n-1)/n}\le Cn\prod_j M_j^{1/n}\), also true when \(I_N=0\). Raise to \(n/(n-1)\); since \(n^{1/(n-1)}\le2\) and \(C^{1/(n-1)}\) is uniformly bounded, absorb the extra factor. Monotone convergence \(U_N\uparrow U\) proves Corollary \ref{kak}. There is no discretization of the direction measures in this argument.

A first power of the determinant is necessary if the exponent on direction products is kept as in the corollary. For independent unit \(v_j\) write \(V=(v_1,\ldots,v_n)\) and \(\delta=|\det V|\). Take each \(\sigma_j\) to be one point mass and \(f_j\) the indicator of the image of \([0,1]^{n-1}\) under the other \(n-1\) columns projected to \(v_j^\perp\). Each image has measure \(\delta\): its projected parallelotope volume equals the original \(n\)-volume \(\delta\) when supplemented by the unit column \(v_j\). In coordinates \(x=Vt\), membership in every associated infinite cylinder is equivalent to \(t\in[0,1]^n\), giving intersection volume \(\delta\). If the determinant weight were \(\delta^\alpha\), the quotient of the two sides before their constant would be \(\delta^{(\alpha-1)/(n-1)}\), unbounded as \(\delta\downarrow0\) for \(\alpha<1\).

\section{Higher-dimensional factors and algebraic fibers}
For subspaces \(E_j\subset\mathbb R^n\), write \(\operatorname{BL}(\pi_{E_j^\perp},p_j)\) for the best constant in
\[
 \int_{\mathbb R^n}\prod_j f_j(\pi_{E_j^\perp}x)^{p_j}\,dx
 \le\operatorname{BL}\prod_j\left(\int_{E_j^\perp} f_j\right)^{p_j}.
\]
If the datum is not bounded, use \(\operatorname{BL}^{-1}=0\). Lebesgue measure on zero-dimensional spaces has mass one.
\begin{theorem}\label{higher}
For every probability density \(F\) there are nonnegative jointly measurable functions \(G_k(x,E)\) for \(1\le k=\dim E\le n\) such that
\begin{align}
 \int_{y+E}G_k(x,E)\,d\mathcal H^k(x)&\le1
                  &&\text{for all }y,E;\label{plane}\\
 F(x)^{q-1}\operatorname{BL}(\pi_{E_j^\perp},p_j)^{-1}
 &\le C_{n,q}\prod_jG_{k_j}(x,E_j)^{p_j},\label{blpoint}
\end{align}
where \(p_j>0,\ q=\sum_jp_j>1,\ k_j=\dim E_j\), \(\sum_jp_j(n-k_j)=n\). There is a common full-measure set of \(x\) where \eqref{blpoint} is valid for all such data. In addition, if \(\Sigma\) is the regular portion of the common zero set of \(n-k\) real polynomials \(P_i\) in \(n\) variables (their gradients are linearly independent at points of that portion), then
\begin{equation}\label{alg}
 \int_{\Sigma} G_k(x,T_x\Sigma)\,d\mathcal H^k(x)
         \le C_n\prod_{i=1}^{n-k}(1+\deg P_i).
\end{equation}
For \(k=n\) there are no defining equations; the empty product is one and the regular fiber is the ambient space (or a regular portion of it).
\end{theorem}
This is a pointwise first-inverse-constant factorization rather than a claim to the first Kakeya--Brascamp--Lieb integral inequality, whose broad form was established in \cite{zk}. It also provides a regular algebraic-degree bound; no assertion is made for unrestricted smooth curves.

\subsection{A projected determinant measure}
Begin with the finite-step case and the same \(\Phi,s,R,d,Q_x\) as before. Put \(a=n^2/s\). Define a finite measure \(\lambda_x\) on \(\mathbb R^n\) by summing unit masses at \(ae_j\), \(1\le j\le n\), and the probability distribution of \(D\Phi(x+z)^\top Z\), where \(z\) is uniform on \([-s/2,s/2]^n\) and \(Z\) an independent standard \(D\)-dimensional Gaussian. For an orthonormal basis \(v_1,\ldots,v_k\) of \(E\), define
\begin{equation}\label{Lk}
 L_k(x,E)={\bf1}_{\{F>0\}}(x)d^{-k}
      \int\left|\det(\langle u_i,v_j\rangle)_{i,j\le k}\right|
                 \prod_{i=1}^k d\lambda_x(u_i).
\end{equation}
It does not depend on the selected orthonormal basis, since an orthogonal change has determinant of modulus one. This function is continuous in \(E\) on each Grassmannian at fixed \(x\): it is the integral of the norm of a \(k\)-fold wedge projected onto \(E\), bounded by \(\prod_i|u_i|\), integrable under the product measures because the first moments of each \(\lambda_x\) are finite. Measurability in \((x,E)\) follows from the explicit parameter integrals.

\subsection{Integration on tangent spaces}
We prove a uniform bound for \eqref{Lk} on each algebraic regular portion \(\Sigma\) as in the theorem. Expand the product of the measure terms; fix a selection of \(l\) random-vector terms, their translating vectors \(z_i\), and the remaining \(k-l\) coordinate indices. Remove the coefficient \(a^{k-l}\). The determinant in \eqref{Lk} is then the absolute \(k\)-Jacobian on \(\Sigma\) of the map whose coordinate-type components are \(x\mapsto x_j\) and whose random components are
\[
 U_i(x)=\langle Z_i,\Phi(x+z_i)\rangle \quad (i=1,\ldots,l).
\]
At a fixed \(x,z_i\), \(U_i(x)\) is a standard Gaussian scalar independent of its gradient: the joint vector is Gaussian and \(\langle\Phi,D\Phi\rangle=0\) by differentiating \(|\Phi|^2=1\). The \(Z_i\) are independent. Thus restricting to \(|U_i(x)|\le1\) in the random integration multiplies the expected nonnegative Jacobian by \(c_0^l\), \(c_0=\Pr(|Z_1|\le1)>0\), with no change in the gradient distributions.

Now fix all random vectors and translations and use the change-of-variables formula for the smooth map on the regular manifold where its tangent Jacobian is nonzero: by the local inverse function theorem, there are countably many open injective charts covering this set, and partitioning into disjoint measurable pieces proves the integral of the absolute Jacobian is the integrated number of nondegenerate preimages. Only points in the support \(F>0\) and target \(|U_i|\le1\) are needed; coordinate targets are in \([-R,R]\). For each fixed realization of the random parameters, the target hyperplanes with some random coordinate \(t_i=0\) have zero \(k\)-dimensional Lebesgue measure and hence may be omitted in this area-formula integral; when there are no random coordinates no exclusion is needed. The equation \(U_i(x)=t_i\) implies the polynomial equation
\[
 \langle Z_i,A b(x+z_i)\rangle^2
              -t_i^2|Ab(x+z_i)|^2=0 ,
\]
of degree \(\le2d\). The displayed polynomial equals \(|Ab(x+z_i)|^2(U_i(x)^2-t_i^2)\). At a genuine preimage the factor in parentheses vanishes, so its gradient is \(2t_i|Ab(x+z_i)|^2\nabla U_i\), a nonzero scalar multiple because \(t_i\ne0\) and the normalized vector is everywhere defined. The additional \(k-l\) coordinate equations have degree one, and the original \(n-k\) manifold equations have independent gradients. The resulting \(n\) real polynomial equations in \(n\) variables have an invertible Jacobian at every counted preimage, precisely because the tangent derivative of the component map is invertible there.

We record an elementary bound for this root count. For \(n\) real polynomials \(Q_i\) in \(n\) variables with degrees at most \(D_i\), their invertible real common zeros number at most \(\prod_i(D_i+1)\). Choose any finite selection of such distinct zeros and pairwise disjoint neighborhoods. The invertible Jacobian at each zero permits application of the implicit function theorem to the parameter \(\epsilon\), giving a real zero of the perturbed system \(\widetilde Q_i=Q_i+\epsilon x_i^{D_i+1}\) in each neighborhood for sufficiently small common \(\epsilon\ne0\). These zeros are distinct. In the quotient ring the relation \(x_i^{D_i+1}=-\epsilon^{-1}Q_i(x)\) replaces any monomial \(x^\alpha\) of total degree \(M\) with \(\alpha_i\ge D_i+1\) by a sum of monomials of degree at most \(M-(D_i+1)+D_i=M-1\). Induction on total degree shows that monomials with all exponents \(0\le\alpha_i\le D_i\) span the quotient, with no cycling. Its dimension is therefore at most \(\prod_i(D_i+1)\). Evaluation at any finite number of distinct real solutions gives linearly independent functionals on the quotient: choose a linear form taking distinct values on them by avoiding the finitely many proper hyperplanes of directions orthogonal to their pairwise differences. The univariate Lagrange interpolation polynomials in that form realize each coordinate vector of values, proving independence of the evaluation functionals. The selected number is at most the quotient dimension; since the original finite selection was arbitrary this proves the bound.

It follows that the Jacobian integral for fixed random parameters, with \(|U_i|\le1\), is at most
\(C_n R^{k-l}(2d+1)^l\prod_i(1+\deg P_i)\), by integrating over the target box and applying the preimage bound. Restore the coefficient \(a^{k-l}d^{-k}\), take expectation, divide by \(c_0^l\), and sum over the at most \((n+1)^k\) measure-term choices. Since \(aR\le d\) and \(d\ge1\), this proves
\[
 \int_\Sigma L_k(x,T_x\Sigma)\,d\mathcal H^k\le C_n\prod_i(1+\deg P_i).
\]
For an affine plane use linear defining equations, giving \(\int_{y+E}L_k\le C'_n\) for all its translates. Normalization by an enlarged constant thus gives \eqref{plane} in the step case.

\subsection{The pointwise Brascamp--Lieb comparison}
Fix \(F(x)>0\), and set \(N(v)=\int|\langle u,v\rangle|\,d\lambda_x(u)\), a norm (the coordinate masses provide a positive lower bound). It is equivalent, with constants depending only on \(n\), to \(a|v|+\fint_{Q_x}|D\Phi(z)v|\,dz\): the discrete part is \(a\sum_j|v_j|\), and the Gaussian expectation of an absolute inner product is \(\sqrt{2/\pi}|D\Phi(z)v|\). Let \(T\) be the matrix with columns \(n\) vectors in the compact \(N\)-unit ball that maximize the absolute determinant; the maximum is positive since the ball contains a neighborhood of zero. Replacing the \(i\)-th column by \(Tv/N(Tv)\) for \(v\ne0\) and using the determinant multilinearity gives \(N(Tv)\ge |v_i|\) for all \(i\). Thus \(N(Tv)\ge\|v\|_\infty\). Applying the homogeneous version of \eqref{local} to the columns and \(Q_x\), with the density lower bound \(3^{-n}F(x)\), gives \(F(x)D|\det T|\le C_n\) because each column has \(N\)-norm at most one. Since \(D\ge d^n/n!\),
\begin{equation}\label{Tdet}
 |\det T|\le C_n(d^nF(x))^{-1}.
\end{equation}

Write \(J_E\) for the volume stretch of the restriction of \(T^{-1}\) to \(E\), of dimension \(k\). In \eqref{Lk}, rewrite the entries as \(\langle T^\top u_i,T^{-1}v_j\rangle\) and orthonormalize the \(T^{-1}v_j\) in \(T^{-1}E\), extracting the factor \(J_E\). The remaining absolute determinant is the Gram volume of the row vectors projected into \(T^{-1}E\). Given the previous rows, on the complement of their span choose any unit vector \(v\in T^{-1}E\). The integral over the next row of its distance from the previous span is at least \(\int|\langle T^\top u,v\rangle|d\lambda_x(u)=N(Tv)\ge1/\sqrt n\), using the norm inequality. If prior rows are dependent their Gram volume vanishes and the inequality still holds on multiplying by it. Iterating the factorization of Gram volume as the product of these sequential distances, integrating from the last row backwards, gives an integral at least \(n^{-k/2}\). Hence
\begin{equation}\label{Llower}
 L_k(x,E)\ge c_n d^{-k}J_E .
\end{equation}
For the Brascamp--Lieb datum test the inequality with the projection indicators of the ellipsoid \(K=T(B_2^n)\). Their product is one on \(K\). Its projected volume onto \(E^\perp\) is \(|B_2^{n-k}|\,|\det T|J_E\): indeed the projection map is given by the block of \(TT^\top\) on \(E^\perp\); the determinant of that block equals \(\det(TT^\top)\) times the determinant of the complementary block of \((TT^\top)^{-1}\) on \(E\), by Jacobi's complementary minor identity: in the orthogonal decomposition \(E^\perp\oplus E\), write \(TT^\top=\begin{pmatrix}A&B\\B^\top&C\end{pmatrix}\); its determinant is \(\det A\det(C-B^\top A^{-1}B)\), and the lower diagonal block of its inverse is \((C-B^\top A^{-1}B)^{-1}\). The square root of the latter block determinant is exactly \(J_E\). When \(E^\perp=\{0\}\) all empty determinants equal one and the identity follows directly. Therefore
\[
 \operatorname{BL}\ge |K|/\prod_j |\pi_{E_j^\perp}K|^{p_j}
 \ge c_{n,q}|\det T|^{1-q}\prod_j J_{E_j}^{-p_j}.
\]
Because \(\sum_j p_jk_j=n(q-1)\), \eqref{Tdet} and \eqref{Llower} imply
\(F(x)^{q-1}\operatorname{BL}^{-1}\le C_{n,q}\prod_j L_{k_j}(x,E_j)^{p_j}\).
For \(F(x)=0\) the bound is automatic. This proof also covers \(k_j=n\), with projection to a point interpreted as stated above.

\subsection{Common countable assembly}
Use the step decomposition \(F\le\sum_i a_i F_i\) in Section 6 and let \(L_{k,i}\) be the corresponding step constructions. Put
\(G_k=C_n^{-1}\sum_i a_i^{k/n} L_{k,i}\)
with \(C_n\) sufficiently large so \eqref{plane} holds, since \(\sum_i a_i^{k/n}\le\sum_i 2^{-ki}\le2\); the same bound proves \eqref{alg}. For arbitrary \(E\), the wedge determinant in \eqref{Lk} expands by Cauchy--Binet into the coordinate \(k\)-minors with coefficients bounded by one. Its absolute value is at most the sum of their absolute values, so \(L_{k,i}(x,E)\) is dominated by the sum of the functions for the finitely many coordinate \(k\)-planes. The series for those planes is finite for almost every \(x\) by \eqref{plane} and Fubini; simultaneously for all \(k\) we set the others to zero on this common exceptional set. This affects neither \eqref{plane} nor \eqref{alg} except possibly by decreasing the integrals.

For each step, raise the pointwise estimate to the power \(1/(q-1)\), multiply by \(a_i\), and sum:
\[
 F(x)\operatorname{BL}^{-1/(q-1)}
 \le C_{n,q}\sum_i\prod_j(a_i^{k_j/n}L_{k_j,i}(x,E_j))^{p_j/(q-1)} .
\]
Use H\"older in the index \(i\) with weights \(\theta_j=p_jk_j/[n(q-1)]\) summing to one; if \(z_{ij}=a_i^{k_j/n}L_{k_j,i}\), the corresponding factors are
\((\sum_i z_{ij}^{n/k_j})^{\theta_j}\le(\sum_i z_{ij})^{p_j/(q-1)}\), by \(k_j\le n\) and the embedding \(\ell^1\subset\ell^{n/k_j}\) for nonnegative sequences.
Raising the resulting inequality to \(q-1\) and incorporating the fixed normalizing constants proves \eqref{blpoint}. This completes the construction for arbitrary affine and regular algebraic fibers.

The proofs do not use a single optimal transport potential to lower the determinant's exponent, nor do they infer algebraic bounds for arbitrary smooth surfaces without a degree control. The iteration, entropy bound, elementary root count and summation are analytic; no numerical certificate is required.

\section*{AI assistance and author responsibility}
OpenAI ChatGPT assisted with mathematical reasoning, literature examination, editing and LaTeX typesetting. The authors take full responsibility for the content of this paper.


\begin{thebibliography}{9}
\bibitem{bc} S. Brazitikos and A. Carbery, \emph{Factorisation, Brascamp--Lieb and Multilinear Kakeya via optimal mass transport}, arXiv:2612.38910v1 (2026), \url{https://arxiv.org/abs/2612.38910v1}.
\bibitem{cv} A. Carbery and S. I. Valdimarsson, \emph{The endpoint multilinear Kakeya theorem via the Borsuk--Ulam theorem}, arXiv:1205.6371 (2012), \url{https://arxiv.org/abs/1205.6371}.
\bibitem{guth} L. Guth, \emph{The endpoint case of the Bennett--Carbery--Tao multilinear Kakeya conjecture}, Acta Math. \textbf{205} (2010), 263--286, \url{https://arxiv.org/abs/0811.2251}.
\bibitem{hj} Y. He and C. Jian, \emph{Endpoint curved Kakeya--Brascamp--Lieb inequalities and low regularity}, arXiv:2612.20799v1 (13 December 2026), \url{https://arxiv.org/abs/2612.20799v1}.
\bibitem{jlt} A. Jambulapati, J. Li and K. Tian, \emph{Radial isotropic position via an implicit Newton's method}, arXiv:2504.05687 (2025), \url{https://arxiv.org/abs/2504.05687}.
\bibitem{zk} P. Zorin-Kranich, \emph{Kakeya--Brascamp--Lieb inequalities}, Collect. Math. \textbf{71} (2020), 471--492, \href{https://doi.org/10.1007/s13348-019-00273-2}{doi:10.1007/s13348-019-00273-2}.
\end{thebibliography}
\end{document}